\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\allowdisplaybreaks
\hypersetup{pdftitle={Uniform coefficient bounds for Rippon's exponential iterates},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title{Uniform coefficient bounds for Rippon's exponential iterates}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $P_0(t)=-1$ and $P_{n+1}(t)=\exp(tP_n(t))-1$. We prove that every Taylor coefficient of every $P_n$ has modulus at most $9.84$. The proof propagates an integral bound backwards from the attracting regime on each circle in the unit disc. For the stabilized diagonals we obtain a pointwise bound on the generating function and a sum of squares at most $16/3$. Rippon's proposed constant $1$ remains open.
\end{abstract}

\section{The coefficient problem}
Write $c_{n,m}=[t^m]P_n(t)$. Rippon asks whether $|c_{n,m}|\le1$ for all $n,m$ \cite[Problem 7.54]{HL}. The leading term of $P_n$ is $-t^n$, so such an estimate would be sharp. Earlier work of SciNet \cite{S} gives a decomposition by diagonals and reports exact checks through degree $1000$. Our first estimate treats all indices at once.

\begin{theorem}\label{main}
For all $n,m\ge0$ we have $|c_{n,m}|\le246/25$.
\end{theorem}
The key is to factor an upper bound for the positive part of a logarithm into two terms with computable circular means. This avoids estimating the absolute value of an analytic function by the mean of the absolute value of its real part.

\section{A backwards estimate}
Use normalized angular measure on the circle $|t|=\rho$, where $0<\rho<1$. Write
\[
 X_n=tP_n,\qquad u_n=\operatorname{Re} X_n,
 \qquad \beta_n=\int u_n^+=\int u_n^- .
\]
The last equality follows from $X_n(0)=0$. All these means depend on $\rho$.

\begin{lemma}
With $a=\sqrt{12}$ we have
\[
 \beta_n\le \log 4 + 2\log\left(1+\frac{\beta_{n+1}}{a\rho}\right).
\]
\end{lemma}
\begin{proof}
For complex $A,B$ of nonnegative real part and $|\xi|=1$,
\[
 |1+\xi(A-B)|\le 1+|A|+|B|
 \le 4\,|1+A/a|\,|1+B/a|.
\]
Indeed, writing $x=|A|/a$, $y=|B|/a$, the middle term is the bilinear form on $(1,x)$ and $(1,y)$ with matrix
$\left(\begin{smallmatrix}1&a\\a&0\end{smallmatrix}\right)$.
Its eigenvalues are $4$ and $-3$, and $|1+A/a|^2\ge1+x^2$, with the analogous inequality for $B$. The last product including the factor $4$ is at least one.

Take holomorphic $F_+,F_-$ in the disc of radius $\rho$ whose real parts are the Poisson extensions of $u_{n+1}^+,u_{n+1}^-$ and whose values at zero are $\beta_{n+1}$. Then $X_{n+1}=F_+-F_-$. On a smaller circle $|t|=r$, apply the inequality with $A=F_+/r$, $B=F_-/r$ and $\xi=r/t$. Since $1+X_{n+1}/t=e^{X_n}$, we obtain
\[
 u_n^+\le\log 4+\log|1+F_+/(ar)|+\log|1+F_-/(ar)|.
\]
The logarithms on the right are harmonic as functions of $t$ for fixed $r$, since their arguments before taking moduli have positive real parts. Average and let $r\uparrow\rho$. Only $u_n^+$ needs boundary continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For each $0<|t|<1$, $z\mapsto e^{tz}-1$ has an attracting fixed point at zero. Its only finite singular value is $-1$, as follows from the logarithmic inverse. By the attracting basin theorem \cite[Theorem~7]{B}, $P_N(t)\to0$. On $|t|=\rho$ the contraction estimate
$|e^{tz}-1|\le(1+\rho)|z|/2$ holds for all sufficiently small $|z|$, uniformly in $t$. Each parameter has a neighbourhood where the orbit enters this disc at a fixed time. A finite subcover gives uniform convergence and hence $\beta_N\to0$.

Set $b=123/50$. The strict inequality
\[
 4(1+b/\sqrt{12})^2<4(1+b/3.464)^2<11.70
 <\sum_{j=0}^{12}b^j/j!<e^b
\]
uses just rational arithmetic after the first comparison. By continuity, for every $\rho$ sufficiently close to one the lemma sends $[0,b]$ into itself. Starting arbitrarily far out and inducting backwards yields $\beta_n\le b$ for every $n$ on every such circle. Finally
\[
 \rho^{m+1}c_{n,m}=2\int u_n(\rho e^{i\theta}) e^{-i(m+1)\theta}\,\frac{d\theta}{2\pi},
 \qquad \rho^{m+1}|c_{n,m}|\le 4\beta_n.
\]
Let $\rho\uparrow1$ with the indices fixed.
\end{proof}

\section{Stabilized coefficients}
The recurrence shows that $P_{n+1}/t^{n+1}-P_n/t^n=O(t^{n+1})$ at zero. Thus $A_j=c_{n,n+j}$ is independent of $n\ge j$, as in \cite{S}. Put $\Phi(t)=\sum_{j\ge0} A_jt^j$. Theorem~\ref{main} and geometric domination give $P_n(t)/t^n\to\Phi(t)$ locally uniformly for $|t|<1$, with the removable values at zero understood.

\begin{theorem}
For $|t|<1$,
\[
 |\Phi(t)|\le 4\left|\frac{1-t}{2-t}\right|\le\frac83,
 \qquad \sum_{j\ge0}|A_j|^2\le\frac{16}{3}.
\]
\end{theorem}
\begin{proof}
Fix $0<|t|<1$. Under the change $z\mapsto tz$ the iteration becomes that of $E(z)=t(e^z-1)$ starting at $-t$. Its normalized Koenigs coordinate $h(z)=z+O(z^2)$ satisfies $h(E(z))=t h(z)$ in the attracting basin. In particular $h(-t)=\lim_n t^{-n}E^n(-t)=t\Phi(t)$, the Yoccoz function for this family \cite[Section~2]{G}. Here the limit follows from the expansion of $h$ and boundedness of $t^{-n}E^n(-t)$ for fixed $t$.

Put $R=|h(-t)|$. If $R=0$ the bound is immediate. The local inverse $g$ of $h$ extends univalently to $|w|<R$ with image omitting $-t$. To see this, start on a small disc of radius $r<R$. There $h(g(w))=w$ excludes $-t$. Extend to radius $\min(r/|t|,R)$ by
\[
 g(w)=\log(1+g(tw)/t)
\]
with the branch zero at the origin. The formula agrees on the overlap by the functional equation. Its image is in the basin since $E(g(w))=g(tw)$, and $h(g(w))=w$ persists. This proves injectivity and omission at each step. Finitely many steps suffice.

Comparing quadratic coefficients in $E(g(w))=g(tw)$ gives $g(w)=w+w^2/(2(t-1))+O(w^3)$. Therefore
\[
 \frac{g(Rz)}{R(1+g(Rz)/t)}
 =z+R\left(\frac1{2(t-1)}-\frac1t\right)z^2+O(z^3)
\]
is normalized and univalent on the unit disc. Bieberbach's second-coefficient theorem \cite{D} gives the first bound. It extends to $t=0$ by continuity. The maximum of $|(1-t)/(2-t)|$ on the unit circle is $2/3$, at $-1$. Finally $(1-t)/(2-t)=1/2-\sum_{j\ge1} t^j/2^{j+1}$ has squared coefficient norm $1/3$. Apply Parseval on smaller circles and pass to the limit.
\end{proof}
Thus $A_j\to0$, although this says nothing about the rate of decay of coefficients beyond the stabilized range $m\le2n$.

\section*{Acknowledgment of AI assistance}
Anthropic Claude developed the initial argument and draft. OpenAI ChatGPT reviewed the proof, developed the refinements and revised the text.

\end{document}